\pdftrailerid{}
\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{
  pdftitle={A Parity Theorem for Reverse-Complement-Invariant Minimum Decycling Sets in q-ary de Bruijn Graphs},
  pdfauthor={Oleksiy Babanskyy},
  pdfsubject={Research article on reverse-complement-invariant minimum decycling sets},
  pdfkeywords={de Bruijn graph, minimum decycling set, reverse complement, complemented alphabet, DNA, unavoidable set}
}

\setlist{nosep}
\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\A}{\mathcal A}

\newcommand{\RC}{\operatorname{RC}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ind}{\mathbf 1}

\newcommand{\tail}{\operatorname{t}}
\newcommand{\head}{\operatorname{h}}

\newenvironment{boundary}{%
  \begin{quote}\small\textbf{Claim boundary.}\ }{\end{quote}}

\title{A Parity Theorem for Reverse-Complement-Invariant\\
Minimum Decycling Sets in $q$-ary de Bruijn Graphs}
\author{Oleksiy Babanskyy}
\date{}

\begin{document}

\maketitle
\begin{abstract}
Let $\A$ be a finite alphabet with a fixed-point-free involutive complement,
and let reverse complement act on the directed de Bruijn graph $B(q,k)$ by
reversing a word and complementing every letter.  We prove that a
reverse-complement-invariant ordinary minimum decycling set exists if and
only if $k$ is even, for every integer $k\geq2$.  This simultaneously covers
the binary alphabet and the DNA alphabet with $A\leftrightarrow T$ and
$C\leftrightarrow G$.

For odd $k$, a primitive rotation cycle joins two reverse-complement-fixed
lower states in opposite directions. Disjoint complementary alphabet pairs
force at least $q$ deletions beyond the ordinary minimum. For even $k$,
choose injective antisymmetric real weights on
the alphabet and form a weighted cyclotomic selector.  We prove that
arbitrary representatives on its zero-embedding rotation cycles preserve
acyclicity, resolve those ties equivariantly, and establish the exact defect
identity
\[
  \ind_{\RC(M)}-\ind_M=\nabla\chi .
\]
A finite sequence of legal full-alphabet source firings removes this
nonnegative symmetric defect two coordinates at a time.  We also identify a
self-dual spectral ideal that gives a deterministic direct selector, rather
than a simulated firing path.  For integer weights, membership is decidable
with polynomial bit complexity.  The executable finite panel in the repository
checks the binary specialization only; it is convention-level assurance and
is not used in the all-order proof.
\end{abstract}

\tableofcontents

\section{Introduction}
\label{sec:introduction}

Minimum decycling sets in directed de Bruijn graphs are classical
combinatorial objects and underlie several finite-window sequence-sampling
constructions.  Their ordinary minimum is governed by rotation cycles and
unavoidable sets \cite{Mykkeltveit1972,ChamparnaudHanselPerrin2004}.  More
recent work made the move structure of minimum decycling sets explicit
\cite{MarcaisDeBlasioKingsford2024}.  Reverse-complement symmetry imposes a
different constraint: whenever a word is chosen, its reverse complement must
also be chosen.  This is the natural strand symmetry for DNA and was posed
directly in the k-nonical setting \cite{MarcaisElderKingsford2024}.

In Section~5.1 of \cite{MarcaisElderKingsford2024}, the authors identify
the lack of known algorithms for symmetric MDSs; Section~6 also notes the
unknown symmetric minimum size. We answer the following existence part of
that problem: for which word lengths can literal reverse-complement
symmetry attain the ordinary minimum? The answer below classifies every
fixed-point-free complemented alphabet. It does not determine the exact
odd-order constrained minimum or solve the additional path-length
optimization in that work.

\begin{theorem}[Parity theorem]
\label{thm:parity}
Let $\A$ be a finite nonempty alphabet with a fixed-point-free involutive
complement, and put $q=|\A|$.  For every integer $k\geq2$, the directed de
Bruijn graph $B(q,k)$ has a reverse-complement-invariant ordinary minimum
decycling set if and only if $k$ is even.
\end{theorem}

In particular, Theorem~\ref{thm:parity} applies to binary words and to DNA
words under $A\leftrightarrow T$ and $C\leftrightarrow G$.  The case $k=1$
is deliberately outside the theorem: every loop must be deleted, so the
unique ordinary minimum is the whole alphabet and is invariant even though
$k$ is odd.

The two directions use different mechanisms.  At odd order, a primitive
pure-rotation cycle has two reverse-complement-fixed lower endpoints.  One
deletion from that cycle cannot destroy both endpoint-to-endpoint directions,
and reverse complement supplies the opposing residual path. Counting this
obstruction over disjoint alphabet pairs gives at least $q$ additional
deletions. At even order,
we assign distinct nonzero real weights $s(a)$ satisfying
$s(\bar a)=-s(a)$.  A weighted cyclotomic version of the classical selector
then has an exact reverse-complement defect equal to the gradient of an open
half-plane indicator.  Legal full-alphabet source firings remove that defect
monotonically.

The proof yields two complementary constructions.  The first is a finite
descent and exposes the move-theoretic mechanism; every allowed monotone
scheduler uses an explicitly determined number of firings.  The second cuts
the same self-dual residual poset at a spectral midpoint and gives a direct
word-membership rule.  When the weight table is integer-valued, exact
real-algebraic sign determination makes the latter a polynomial-bit
algorithm.  Neither statement supplies a bound on
the longest residual path or a biological performance guarantee.

\paragraph{Relation to prior terminology.}
The phrase ``symmetric decycling set'' has also been used for the ordinary
Mykkeltveit construction based on opposite geometric half-planes
\cite{PellowEtAl2023}.  We use the unambiguous phrase
\emph{reverse-complement-invariant} throughout.

\paragraph{Evidence discipline.}
The all-order proof occupies Sections~\ref{sec:odd}--\ref{sec:parity-proof}.
Section~\ref{sec:validation} records an independent exact implementation of
the binary specialization only as a sign, convention, and mutation check.
No finite census is a premise of Theorem~\ref{thm:parity}.

\paragraph{Organization.}
Section~\ref{sec:normalization} fixes the graph, rotation, and gradient
conventions.  Section~\ref{sec:odd} proves the odd obstruction.  Sections
\ref{sec:seed}--\ref{sec:even} construct and symmetrize the weighted seed.
Section~\ref{sec:direct} gives the direct spectral selector, and
Section~\ref{sec:parity-proof} assembles the parity theorem and its DNA
corollary.  The appendices collect convention maps, technical details, and
the finite binary assurance table.

\begin{boundary}
The mathematical theorem is alphabet-general under a fixed-point-free
complement.  We do not claim an exact odd-order symmetry premium, an optimal
firing path, a quantitative window guarantee, biological performance, or
blanket novelty or priority over unexamined sources.
\end{boundary}

\section{Normalization and prior work}
\label{sec:normalization}

\subsection{Words, graphs, and reverse complement}

Let $\A$ be a finite nonempty alphabet of cardinality $q$, equipped with a
fixed-point-free involution $a\mapsto\bar a$.  Thus $q$ is even.  The binary
specialization has $\bar0=1$, and the DNA specialization has
$\bar A=T$, $\bar C=G$.  For $w=w_0\cdots w_{k-1}$ define
\[
  \RC(w)_i=\overline{w_{k-1-i}}.
\]
The directed vertex de Bruijn graph $B(q,k)$ has vertex set $\A^k$ and an
arc $u\to v$ exactly when
$u_1\cdots u_{k-1}=v_0\cdots v_{k-2}$.  Loops are retained.  Reverse
complement is a directed anti-automorphism:
\[
  u\to v \quad\Longrightarrow\quad \RC(v)\to\RC(u).
\]

A set $M\subseteq\A^k$ is a \emph{decycling set} when
$B(q,k)\setminus M$ is a directed acyclic graph (DAG), and is an
\emph{ordinary minimum decycling set} when its cardinality is minimum among
all decycling sets.  We abbreviate the latter to MDS.  Reverse-complement
invariance means $\RC(M)=M$ as a literal set of labelled words.

The line-graph identity $B(q,k)=L(B(q,k-1))$ lets us regard each length-$k$
word as the labelled lower-state arc
\[
  \tail(w)=w_0\cdots w_{k-2}\longrightarrow
  \head(w)=w_1\cdots w_{k-1}.
\]
Deleting $M$ as vertices of $B(q,k)$ is equivalent to deleting those labelled
arcs from $B(q,k-1)$; acyclicity is equivalent in the two representations.

\subsection{Pure cycling registers and the ordinary minimum}

Let $R(w_0\cdots w_{k-1})=w_1\cdots w_{k-1}w_0$.  A pure cycling register
(PCR) is an orbit under $R$, using distinct rotations only.  Its cardinality
is the minimal period of its words.  PCRs partition $\A^k$, and each is a
directed cycle.  Their number is
\begin{equation}
  N_q(k)=\frac1k\sum_{d\mid k}\varphi(d)q^{k/d}.
  \label{eq:necklace}
\end{equation}
Every decycling set meets every PCR.  The matching construction for arbitrary
finite alphabets is the unavoidable-set theorem of
Champarnaud--Hansel--Perrin \cite{ChamparnaudHanselPerrin2004}; the original
binary construction is due to Mykkeltveit \cite{Mykkeltveit1972}.  Hence the
ordinary minimum cardinality is $N_q(k)$, and an MDS selects exactly one
distinct word from each PCR.  The converse is false: one-per-PCR is only a
local cardinality condition and can leave cycles using several PCRs.  Every
homopolymer $a^k$ is a singleton PCR loop and is a mandatory selection.

\subsection{Full-alphabet source firings}

For $u\in\A^{k-1}$ write
\[
  L(u)=\{au:a\in\A\},\qquad R(u)=\{ua:a\in\A\}.
\]
A forward firing, or full-alphabet $F$-move, is valid at $u$ for a selected
set $M$ when $L(u)\subseteq M$, and then
\[
  F_u(M)=\bigl(M\setminus L(u)\bigr)\cup R(u).
\]
These are literal sets.  The two companion sets overlap only at a
homopolymer loop, which is removed and reinserted.  A valid $F$-move
preserves ordinary-MDS status; this is the standard move of
\cite[Section~4.1]{MarcaisDeBlasioKingsford2024}.  Indeed, before the move
the residual lower graph has no arc entering $u$, whereas afterward it has
no arc leaving $u$.  Any newly created directed cycle would have to enter
$u$ along a restored arc and then leave through a deleted one, which is
impossible.  The result is therefore decycling.  If a newly inserted
outgoing companion other than the common loop had already belonged to
$M$, the result would be a smaller decycling set, contradicting ordinary
minimality; hence cardinality is preserved.

For an integer function $f$ on lower states, fix the gradient convention
\begin{equation}
  (\nabla f)(w)=f(\tail(w))-f(\head(w)).
  \label{eq:gradient}
\end{equation}
The indicator update of a valid firing is $\nabla\ind_u$, including at a
homopolymer loop where both sides vanish.

\subsection{Scope of the imported results}

We import the ordinary cardinality theorem and the standard $F$-move
terminology.  We prove move preservation above, as well as the odd
obstruction, the weighted arbitrary-zero-tie acyclicity
theorem, equivariant zero ties, the exact coboundary, the terminating descent,
and the direct midpoint selector.  The k-nonical paper supplies a dated
formulation of the reverse-complement-constrained problem
\cite{MarcaisElderKingsford2024}; it does not supply the parity theorem or
the construction below.  Our graph-theoretic result does not replace that
paper's optimization, implementation, or window-guarantee analysis.

\section{The odd-order obstruction}
\label{sec:odd}

\begin{theorem}[Odd obstruction]
\label{thm:odd}
For every odd $k=2m+1\geq3$, every reverse-complement-invariant decycling
set $M$ in $B(q,k)$ satisfies
\[
  |M|\geq N_q(k)+q.
\]
In particular, ordinary minimum cardinality is impossible.
\end{theorem}

\begin{proof}
Let $M$ be such a set. Fix a complementary pair $a,\bar a$ and define the
length-$2m$ lower states
\[
  f_m=(a\bar a)^m,\qquad g_m=(\bar a a)^m.
\]
Both are fixed by reverse complement.  The length-$k$ word
\[
  w_m=(a\bar a)^m\bar a
\]
contains $m$ copies of $a$ and $m+1$ copies of $\bar a$.  If it were a
proper $r$-fold power, then $r>1$ would divide both counts, contradicting
$\gcd(m,m+1)=1$.  Its PCR therefore has full length $k$.

In the lower-state graph this PCR contains the direct arc $g_m\to f_m$ and,
through its other $k-1$ arcs, a directed path from $f_m$ to $g_m$.  Denote
this PCR by $C_a$. Every decycling set meets $C_a$. If $M$ selected exactly
one arc of $C_a$, deleting the direct arc would leave the long path, while
deleting any other arc would leave the direct path. Thus one
endpoint-to-endpoint direction would survive.

By reverse-complement invariance of $M$, that surviving path would have an
image directed from the other fixed endpoint back to the first.
Their concatenation is a nonempty closed directed walk and contains a
directed cycle, a contradiction.

Consequently $|M\cap C_a|\geq2$. The mate PCR $\RC(C_a)$ contains the
same number of selected words. These two PCRs are distinct: their counts of
$a$ and $\bar a$ are interchanged. Repeating the argument for each of the
$q/2$ complementary alphabet pairs gives $q$ distinct PCRs, each requiring
at least two selected words. PCRs from different alphabet pairs are disjoint
because their words use disjoint sets of letters. Every other PCR still
requires at least one selected word. Since PCRs partition $\A^k$,
\[
  |M|\geq 2q+\bigl(N_q(k)-q\bigr)=N_q(k)+q.
\]
\end{proof}

The proof does not determine the exact odd excess; no formula inferred from
small odd orders is used below.

\section{The weighted cyclotomic seed and zero-sector ties}
\label{sec:seed}

Assume for this section that $k\geq4$ is even.  Choose an injective map
\[
  s:\A\longrightarrow\mathbb R\setminus\{0\},
  \qquad s(\bar a)=-s(a).
\]
Such a map exists by assigning distinct positive magnitudes to the
complement pairs.  For DNA one may use
$s(A)=-2,s(C)=-1,s(G)=1,s(T)=2$.
The existence, descent, and direct-selector arguments use only real
arithmetic, signs, and injectivity.  Integrality will be imposed separately
in Corollary~\ref{cor:complexity}, where a finite exact encoding and a bit
complexity bound are required.
Put $\zeta=e^{2\pi i/k}$ and, for $w=w_0\cdots w_{k-1}$, define
\[
  P_s(w)=\sum_{j=0}^{k-1}s(w_j)\zeta^{j+1},
  \qquad W_s(w)=\sum_{j=0}^{k-1}s(w_j).
\]
For $u=u_0\cdots u_{k-2}$ define
\[
  \lambda_s(u)=\sum_{j=0}^{k-2}s(u_j)
    \sin\!\left(\frac{2\pi(j+1)}k\right),
  \qquad \chi(u)=\ind[\lambda_s(u)>0].
\]

\begin{lemma}[Weighted covariance]
\label{lem:covariance}
For every length-$k$ word $w$,
\[
  P_s(Rw)=\zeta^{-1}P_s(w),\quad
  P_s(\RC w)=-\overline{P_s(Rw)},\quad
  P_s(R\RC w)=-\overline{P_s(w)}.
\]
Moreover
\[
  \operatorname{Im}P_s(w)=\lambda_s(\tail(w)),\qquad
  \operatorname{Im}P_s(Rw)=\lambda_s(\head(w)),
\]
and $\lambda_s(\RC u)=\lambda_s(u)$ on lower words.
\end{lemma}

\begin{proof}
The rotation identity follows by reindexing and $\zeta^k=1$.  Antisymmetry
of $s$ gives
\[
  P_s(\RC w)
  =-\sum_j s(w_j)\zeta^{-j}
  =-\overline{P_s(Rw)}.
\]
Rotating gives the third identity.  The omitted final letter of
$\tail(w)$ multiplies $\zeta^k=1$ and contributes no imaginary part; apply
the same observation to $Rw$ for the head.  Finally, reindexing the lower
sum, using antisymmetry and
$\sin(2\pi(k-r)/k)=-\sin(2\pi r/k)$, proves lower-word invariance.
\end{proof}

\subsection{The selector}

On each PCR with nonzero embedding select one word by the rule
\begin{enumerate}
  \item select the point on the negative real axis, if it occurs;
  \item otherwise select the unique $w$ satisfying
  $\operatorname{Im}P_s(w)<0<\operatorname{Im}P_s(Rw)$.
\end{enumerate}
On a PCR where $P_s$ vanishes identically, select an arbitrary representative
for now.  Call the resulting set $M_0$ and write $m_0=\ind_{M_0}$.

\begin{lemma}[Full period and uniqueness]
\label{lem:selector-unique}
Every nonzero embedded PCR has full period $k$, and the selector above is
unique.
\end{lemma}

\begin{proof}
If a word in a nonzero PCR had period $d<k$, then
$P_s(R^dw)=\zeta^{-d}P_s(w)=P_s(w)$ would force $P_s(w)=0$.  The nonzero
rotations therefore form a nondegenerate regular $k$-gon.  Since $k$ is
even, a negative-real vertex is unique when present; if no real vertex is
present, clockwise rotation gives exactly one strict lower-to-upper crossing.
\end{proof}

\begin{theorem}[Arbitrary-zero-tie acyclicity]
\label{thm:arbitrary-zero}
Every choice of one representative on each zero-embedding PCR produces an
ordinary MDS $M_0$.
\end{theorem}

\begin{proof}
Set $Q_s=P_s-W_s$.  If
$y=w_1\cdots w_{k-1}a$ follows $w=w_0\cdots w_{k-1}$ and
$\delta=s(a)-s(w_0)$, then
\[
  P_s(y)=\zeta^{-1}P_s(w)+\delta,\qquad
  W_s(y)=W_s(w)+\delta,\qquad
  Q_s(y)=-W_s(w)+\zeta^{-1}P_s(w).
\]
A residual path cannot pass from $\operatorname{Im}P_s\leq0$ to
$\operatorname{Im}P_s>0$: the strict crossing and departure from the
negative ray are selected.  Hence a residual cycle lies wholly in the open
upper or closed lower half-plane.

Write $\theta=2\pi/k$ and $P_s(w)=\rho e^{i\phi}\neq0$.  Along an edge whose
endpoints remain in the open upper region,
\begin{equation}
  \operatorname{Re}Q_s(y)-\operatorname{Re}Q_s(w)
  =2\rho\sin(\theta/2)\sin(\phi-\theta/2)>0.
  \label{eq:q-monotone}
\end{equation}
Along a residual edge in the closed lower region the same expression is
strictly negative: the negative-ray starting point was selected and the
remaining angular interval is $\pi+\theta\leq\phi\leq2\pi$.  Thus a
residual cycle could only consist of edges beginning at $P_s=0$.

If consecutive labels $w$ and $y$ both have zero embedding, then
$P_s(y)=s(a)-s(w_0)=0$.  Injectivity of $s$ gives $a=w_0$, so the edge is a
pure rotation.  Such a cycle is exactly a zero-embedding PCR, from which one
word was selected.  This final contradiction proves acyclicity.  Since
$M_0$ meets every PCR exactly once, it has cardinality $N_q(k)$.
\end{proof}

\subsection{Equivariant zero ties}

Reverse complement permutes the zero PCRs.  On a paired orbit
$\{C,\RC(C)\}$, choose $w\in C$ and $\RC(w)$ in its mate.  On a stable PCR,
choose one of its two reverse-complement-fixed rotations; the
alphabet-general fixed-rotation lemma is proved in
Appendix~\ref{app:technical}.  From now on $M_0$ denotes a seed with these
equivariant zero ties.  The zero-sector part of $m_0$ is then literally
reverse-complement invariant.

\section{The half-plane coboundary}
\label{sec:coboundary}

\begin{theorem}[Exact reverse-complement defect]
\label{thm:coboundary}
For every length-$k$ word $w$,
\begin{equation}
  m_0(\RC w)-m_0(w)
  =\chi(\tail(w))-\chi(\head(w))
  =(\nabla\chi)(w).
  \label{eq:coboundary}
\end{equation}
Equivalently, $\ind_{\RC(M_0)}-\ind_{M_0}=\nabla\chi$.
\end{theorem}

\begin{proof}
Put
$A=\operatorname{Im}P_s(w)$ and
$B=\operatorname{Im}P_s(Rw)$.  Lemma~\ref{lem:covariance} sends the ordered
imaginary coordinates of $\RC(w)$ to $(B,A)$.  If $A$ and $B$ are nonzero,
the selector rule gives
\[
  m_0(\RC w)-m_0(w)
  =\ind[B<0<A]-\ind[A<0<B]
  =\ind[A>0]-\ind[B>0].
\]

The ray cases fix the sign convention.  If $A=0$, write
$P_s(w)=r\in\mathbb R$.  Then
$B=-r\sin(2\pi/k)$: for $r<0$ both sides are $-1$, and for $r>0$ both are
zero.  If $B=0$, write $P_s(Rw)=r\in\mathbb R$: for $r>0$ both sides are
$+1$, and for $r<0$ both are zero.  When $k>2$, simultaneous vanishing of
$A$ and $B$ with $P_s(w)\neq0$ is impossible.  In the zero sector, the
chosen ties are equivariant, while both lower imaginary coordinates vanish.

Finally, Lemma~\ref{lem:covariance} identifies the sign difference with
$\chi(\tail(w))-\chi(\head(w))$ under convention~\eqref{eq:gradient}.
\end{proof}

The open upper half-plane and the negative-real-axis convention are
load-bearing.  Equation~\eqref{eq:coboundary} is a literal edgewise identity,
not an averaged symmetry statement.

\section{Legal defect descent and even existence}
\label{sec:even}

Reverse complement carries an ordinary MDS to an ordinary MDS because it
reverses directed cycles bijectively.

\begin{lemma}[Positive-potential firing]
\label{lem:positive-firing}
Let $A$ and $N$ be ordinary MDSs and suppose
\[
  \ind_N-\ind_A=\nabla f
\]
for an integral potential $f\geq0$ with minimum zero.  If $A\neq N$, some
lower state $u$ with $f(u)>0$ admits a valid full-alphabet $F$-move from $A$.
\end{lemma}

\begin{proof}
Assume otherwise.  At every positive state $u$, failure of the source
condition supplies an incoming residual arc $v\to u$.  It may be chosen
nonloop: a residual loop would already contradict that $A$ is decycling.
Since this arc is not in $A$,
\[
  \ind_N(v\to u)=f(v)-f(u)\in\{0,1\},
\]
so $f(v)\geq f(u)>0$.  Iterating the predecessor choice within the finite
positive support eventually produces a directed residual cycle, a
contradiction.
\end{proof}

\begin{lemma}[Defect-paired update]
\label{lem:paired-update}
Suppose an ordinary MDS $A$ satisfies
\[
  \ind_{\RC(A)}-\ind_A=\nabla f,\qquad
  f\geq0,\qquad f\circ\RC=f,\qquad \min f=0.
\]
If $A$ is not invariant, fire an enabled positive state $u$ supplied by
Lemma~\ref{lem:positive-firing}.  The new MDS $A'=F_u(A)$ satisfies the same
conditions with
\[
  f'=f-\ind_u-\ind_{\RC(u)}.
\]
Moreover $u\neq\RC(u)$ and $\sum f'=\sum f-2$.
\end{lemma}

\begin{proof}
The physical firing gives $\ind_{A'}-\ind_A=\nabla\ind_u$.  Reverse
complement reverses lower arcs, hence sends this gradient to
$-\nabla\ind_{\RC(u)}$.  Subtracting the update from its image gives
\[
  \ind_{\RC(A')}-\ind_{A'}
  =\nabla\bigl(f-\ind_u-\ind_{\RC(u)}\bigr).
\]
The lower length $k-1$ is odd, so a reverse-complement-fixed lower word would
have a central letter fixed by complement; therefore $u\neq\RC(u)$.  Symmetry
of $f$ makes both decremented coordinates positive.  Nonnegativity,
symmetry, and minimum zero are preserved, and the total decreases by two.
\end{proof}

\begin{theorem}[Even-order descent]
\label{thm:even-descent}
For every even $k\geq4$, the seed $M_0$ reaches a literal
reverse-complement-invariant ordinary MDS by legal full-alphabet $F$-moves.
Every scheduler that repeatedly uses Lemma~\ref{lem:positive-firing} executes
exactly
\begin{equation}
  \frac12\bigl|\{u\in\A^{k-1}:\lambda_s(u)>0\}\bigr|
  \label{eq:move-count}
\end{equation}
physical firings.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:coboundary} initializes the symmetric nonnegative potential
$f=\chi$.  Its minimum is zero: every homopolymer lower word $a^{k-1}$ has
\[
  \lambda_s(a^{k-1})
  =s(a)\sum_{j=1}^{k-1}\sin(2\pi j/k)=0.
\]
While the current MDS is not invariant, Lemmas
\ref{lem:positive-firing}--\ref{lem:paired-update} supply another legal move
and decrease $\sum f$ by two.  The process terminates.

At an invariant terminal, $\nabla f=0$.  The lower de Bruijn graph is
strongly connected---append the letters of any target word---so $f$ is
constant.  Its preserved minimum is zero, hence $f=0$.  Conversely the
potential cannot vanish before the indicator defect does.  Starting from the
$0$--$1$ potential $\chi$ therefore gives exactly~\eqref{eq:move-count}
moves.
\end{proof}

The theorem asserts neither uniqueness of the terminal, confluence, nor
shortest distance among unrestricted firing paths.  A ``paired update'' is
one physical firing whose defect potential changes at two lower states, not
two simultaneous firings.

\section{A direct spectral construction}
\label{sec:direct}

The descent proves existence but need not be simulated.  This section
selects a particular self-dual ideal of positive lower states and thereby
gives a direct terminal formula.

Fix any total order on $\A$ and use its lexicographic extension to lower
words.  Write $\vartheta(u)=\RC(u)$ and define
\[
  \psi_s(u)=\sum_{j=0}^{k-2}s(u_j)(\zeta^{j+1}-1),\qquad
  r_s(u)=\operatorname{Re}\psi_s(u),\qquad
  U=\{u:\lambda_s(u)>0\}.
\]
The final coefficient of $P_s(ua)-W_s(ua)$ is
$s(a)(\zeta^k-1)=0$, so
\begin{equation}
  \psi_s(u)=P_s(ua)-W_s(ua)
  \label{eq:psi-suffix-independent}
\end{equation}
for every appended letter $a$.

Define $a_\star:\A^{k-1}\to\{0,1\}$ by
\begin{equation}
  a_\star(u)=1
  \quad\Longleftrightarrow\quad
  u\in U\ \text{ and }\
  \bigl(r_s(u)<0\ \text{ or }\
  [r_s(u)=0\ \text{ and }u<\vartheta(u)]\bigr).
  \label{eq:astar}
\end{equation}

\begin{lemma}[Self-dual spectral ideal]
\label{lem:spectral-ideal}
The set $A_\star=\{u:a_\star(u)=1\}$ is an order ideal in the residual seed
graph induced by $U$, and
\begin{equation}
  a_\star(u)+a_\star(\vartheta u)=\chi(u)
  \label{eq:self-dual-ideal}
\end{equation}
for every lower word $u$.
\end{lemma}

\begin{proof}
Reindexing as in Lemma~\ref{lem:covariance} gives
\[
  \psi_s(\vartheta u)=-\overline{\psi_s(u)}.
\]
Thus $\lambda_s(\vartheta u)=\lambda_s(u)$ and
$r_s(\vartheta u)=-r_s(u)$.  Since $k-1$ is odd and the complement has no
fixed letter, $\vartheta$ has no fixed lower word.  Formula
\eqref{eq:astar} therefore chooses exactly one member of every
$\vartheta$-pair in $U$, proving~\eqref{eq:self-dual-ideal}.

Now let $w:u\to v$ be an edge with $u,v\in U$.  Both consecutive imaginary
coordinates are positive, so $w$ is not selected by the seed.  From
\eqref{eq:psi-suffix-independent} and rotation covariance,
\begin{equation}
  \psi_s(v)-\psi_s(u)=(\zeta^{-1}-1)P_s(w).
  \label{eq:r-increment}
\end{equation}
Writing $P_s(w)=\rho e^{i\phi}$ and $\alpha=2\pi/k$, the two positive
imaginary coordinates imply $\alpha<\phi<\pi$.  Hence
\[
  r_s(v)-r_s(u)
  =2\rho\sin(\alpha/2)\sin(\phi-\alpha/2)>0.
\]
If $v\in A_\star$, then $r_s(v)\leq0$, so every predecessor $u$ has
$r_s(u)<0$ and lies in $A_\star$.  This is the ideal property.  Strictness
also shows that no residual edge joins two zero-level states, so the
lexicographic tie in~\eqref{eq:astar} cannot spoil ideality.
\end{proof}

\begin{theorem}[Direct spectral MDS]
\label{thm:direct}
For every even $k\geq4$, the function
\begin{equation}
  m_\star(w)=m_0(w)+a_\star(\tail(w))-a_\star(\head(w))
  \label{eq:direct-selector}
\end{equation}
is the indicator of a literal reverse-complement-invariant ordinary MDS.
\end{theorem}

\begin{proof}
Fire the states of $A_\star$ in any predecessor-first order.  Consider an
incoming edge $x\to u$ when $u$ is to be fired.  If it was selected by
$M_0$, nothing is required.  Otherwise it is an edge of the residual seed
graph.  If $x\notin U$, the defect identity~\eqref{eq:coboundary} and
Booleanity would force that edge to be selected by $M_0$, a contradiction.
Thus $x\in U$; ideality puts $x$ in $A_\star$, and it was fired earlier,
selecting its outgoing edge to $u$.  No state of $U$ is a
homopolymer, since the complete sine sum is zero there.  Thus all incoming
companions of $u$ are selected and the full-alphabet firing is legal.

The cumulative indicator update is exactly~\eqref{eq:direct-selector}; in
particular it is $0$--$1$ valued and remains an ordinary MDS.  For
$w:u\to v$, equation~\eqref{eq:self-dual-ideal} gives
\[
  (\nabla a_\star)(\RC w)
  =(\nabla a_\star)(w)-(\nabla\chi)(w).
\]
Combining this with~\eqref{eq:coboundary} yields
$m_\star(\RC w)=m_\star(w)$.
\end{proof}

The construction is direct in a precise sense: membership of a queried word
uses the seed rule and the two endpoint values in~\eqref{eq:astar}, not a
materialized list of firings or of $q^{k-1}$ lower states.  For a deterministic
seed, order PCRs by their lexicographically least word.  In each paired
zero-PCR orbit, select the least word of the smaller PCR and its reverse
complement in the mate; on a stable zero PCR select the least of the two
fixed rotations.

\begin{corollary}[Real-weight family]
\label{cor:real-weights}
For every injective map
$s:\A\to\mathbb R\setminus\{0\}$ satisfying
$s(\bar a)=-s(a)$, the seed construction produces an ordinary MDS, and both
the legal defect descent and direct selector produce
reverse-complement-invariant ordinary MDSs at every even $k\geq4$.  No
integrality hypothesis on $s$ is needed for these existence statements.
\end{corollary}

\begin{proof}
Weighted covariance uses only real linearity, antisymmetry, and complex
conjugation.  The zero-sector argument additionally uses injectivity to
deduce equality of letters from equality of weights.  The coboundary uses
only signs, while its nonnegative integral potential is the indicator
$\chi$, not the alphabet weight map.  Finally, the direct construction uses
the real order of $\lambda_s$ and $r_s$.  Thus every preceding step remains
valid for the stated real weights.
\end{proof}

\begin{corollary}[Exact membership complexity]
\label{cor:complexity}
Given the complement table, the integer weights, and an even length $k\geq4$, a
queried word's membership in the MDS of Theorem~\ref{thm:direct} is decidable
with preprocessing time, query time, and working memory polynomial in $k$,
$q$, and the bit length of the weight table.  The algorithm uses exact
arithmetic and stores no object of size $q^{k-1}$ or $q^k$.
\end{corollary}

\begin{proof}
Appendix~\ref{app:technical} reduces every required real and imaginary sign
to the sign of an integer polynomial at $2\cos(2\pi/k)$, supplies an explicit
algebraic separation bound, and invokes standard polynomial-bit real
algebraic arithmetic.  In the zero-PCR branch, at most $k$ distinct rotations
and their reverse complements are inspected.  All remaining operations are
linear scans or lexicographic comparisons of words of length at most $k$.
\end{proof}

\section{The \texorpdfstring{$q$}{q}-ary parity theorem}
\label{sec:parity-proof}

The only even order not covered by the cyclotomic argument is $k=2$.

\begin{lemma}[The base case]
\label{lem:k2}
For every fixed-point-free complemented alphabet, $B(q,2)$ has a literal
reverse-complement-invariant ordinary MDS.
\end{lemma}

\begin{proof}
Choose one representative $a_i$ from each complement pair and impose the
complement-reversing order
\[
  a_1<\cdots<a_{q/2}<\bar a_{q/2}<\cdots<\bar a_1.
\]
Delete the word $xy$ exactly when $y\leq x$.  Every residual lower arc is
strictly increasing, so the residual graph is acyclic.  The deletion rule is
invariant because $y\leq x$ if and only if
$\bar x\leq\bar y$.  It deletes all $q$ loops and one orientation of every
unordered pair, hence
\[
  q+\frac{q(q-1)}2=\frac{q(q+1)}2=N_q(2).
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:parity}]
For even $k\geq4$, choose any injective antisymmetric nonzero real weight map.
Theorem~\ref{thm:even-descent} gives an invariant ordinary MDS, and
Theorem~\ref{thm:direct} gives a deterministic direct choice of one.  The
case $k=2$ is Lemma~\ref{lem:k2}.  Theorem~\ref{thm:odd} excludes ordinary
minimum cardinality at every odd $k\geq3$.
\end{proof}

\begin{corollary}[DNA]
\label{cor:dna}
Let $\A=\{A,C,G,T\}$ with $A\leftrightarrow T$ and
$C\leftrightarrow G$.  For every $k\geq2$, $B(4,k)$ has a
reverse-complement-invariant ordinary minimum decycling set if and only if
$k$ is even.  At even $k$ its cardinality is
\[
  N_4(k)=\frac1k\sum_{d\mid k}\varphi(d)4^{k/d}.
\]
One concrete direct construction uses weights $(-2,-1,1,2)$ in the order
$(A,C,G,T)$. At every odd $k\geq3$, an RC-invariant decycling set has
cardinality at least $N_4(k)+4$.
\end{corollary}

For completeness, define the symmetry-constrained minimum
\[
  \tau_{\RC}(q,k)=
  \min\{|M|:M\subseteq\A^k,\ \RC(M)=M,\ B(q,k)\setminus M\text{ is a DAG}\}
\]
and the premium $\Delta_q(k)=\tau_{\RC}(q,k)-N_q(k)$.  The theorem says
\[
  \Delta_q(k)=0\quad(k\text{ even}),
  \qquad
  \Delta_q(k)\geq q\quad(k\geq3\text{ odd}).
\]
No exact formula for the odd premium is asserted.

\section{Exact finite assurance and reproducibility}
\label{sec:validation}

The proof above is deductive and alphabet-general.  The public executable
capsule is deliberately restricted to the binary specialization: it
reconstructs $k=2,4,6,8,10,12$ using exact cyclotomic
coordinates, verifies one-per-PCR selection, residual acyclicity, the
edgewise coboundary, every legal firing, and the final literal symmetry.
Keeping this scope explicit avoids presenting a finite sample as evidence for
an all-order or alphabet-general quantifier.

Two implementations are used.  The producer represents exact coordinates in
the appropriate quadratic or cyclotomic integer rings and uses Kahn's
algorithm for the residual DAG.  The independent validator uses frozen exact
coordinate tables and a recursive DFS DAG oracle; it does not import the
producer.  Both reconstruct the complete scientific payload rather than
comparing only summary counts.

The panel reports six rows and 612 legal source firings.  Seven scientific
mutations alter rotation, gradient, half-plane, ray, zero-tie, paired-update,
or firing conventions; seven independent envelope mutations alter retained
scientific fields.  Every mutation must be rejected.  Appendix
\ref{app:finite} gives the finite table, and the repository documentation
gives the exact replay commands and stable payload identity.

This executable layer neither implements the direct $q$-ary membership
algorithm of Corollary~\ref{cor:complexity} nor tests genomic data.  Those
absences are intentional: the repository accompanies a mathematical article,
not a sequence-analysis software release.

\section{Boundaries and outlook}
\label{sec:outlook}

The parity theorem settles whether literal reverse-complement symmetry can be
achieved at the ordinary necklace bound for every finite alphabet with a
fixed-point-free complement.  Several nearby questions remain distinct.

\begin{enumerate}
  \item The exact premium $\Delta_q(k)$ at odd orders is not determined.
  The proof gives the uniform lower bound $q$ by counting disjoint
  obstructions, one for each complementary alphabet pair. This is a lower
  bound, not an equality claim or a packing--covering theorem.

  \item The descent does not identify a unique terminal or a shortest path.
  The direct selector chooses one terminal after fixing weights and a total
  alphabet order, but different choices may produce different MDSs.

  \item Minimum cardinality implies that the residual graph is acyclic, but
  it does not bound its longest directed path.  Quantitative window guarantees
  require a separate analysis.

  \item The fixed-point-free hypothesis is structural.  If a complement has
  fixed letters, lower reverse-complement fixed points and odd-order PCR
  arguments change.  The exceptional order $k=1$ also behaves differently.

  \item Corollary~\ref{cor:complexity} is a word-membership theorem, not a
  claim that explicitly listing an exponentially large MDS takes polynomial
  total time.

  \item No biological conservation, density, runtime, memory, clinical, or
  application-performance conclusion follows from the graph theorem alone.
\end{enumerate}

The self-dual ideal description may nevertheless be useful independently of
the present proof: it converts a global symmetry condition into an exact
local membership rule while retaining the ordinary optimum.  Understanding
which choices of weights and midpoint ties also optimize residual-path
statistics is a natural next mathematical problem.

\section*{Use of generative AI}
\addcontentsline{toc}{section}{Use of generative AI}

Generative-AI assistants contributed substantively to the mathematical
development, including candidate proof arguments, symbolic identities,
construction and verification code, adversarial checks, and manuscript
drafting. The author selected the problem, directed the research process,
and is responsible for the article's claims and final text. The two exact
implementations are distinct, but the AI-assisted review process does not
constitute independent specialist peer review. No end-to-end formal
proof-assistant certification is claimed.

\appendix
\section{Convention dictionary}
\label{app:conventions}

\begin{center}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.28\textwidth}p{0.62\textwidth}}
\toprule
Object & Frozen convention\\
\midrule
alphabet & finite, nonempty, fixed-point-free involutive complement\\
de Bruijn orientation & $u\to v$ when the suffix of $u$ equals the prefix of $v$\\
rotation & $R(w_0\cdots w_{k-1})=w_1\cdots w_{k-1}w_0$\\
reverse complement & reverse, complement; directed anti-automorphism\\
PCR & set of distinct rotations; never an unfolded length-$k$ list\\
lower-state arc & $w:\tail(w)=w_0\cdots w_{k-2}\to\head(w)=w_1\cdots w_{k-1}$\\
weights & existence: injective nonzero reals with $s(\bar a)=-s(a)$;
exact bit complexity: integers\\
gradient & $(\nabla f)(w)=f(\tail(w))-f(\head(w))$\\
half-plane & open upper half-plane; negative-real-axis selector\\
$F$-move & all $q$ incoming companions replaced by all $q$ outgoing companions\\
set equality & literal labelled-word equality unless stated otherwise\\
MDS & ordinary cardinality minimum plus a literal residual DAG\\
finite evidence & binary exact panel; never an all-order or $q$-ary premise\\
\bottomrule
\end{tabular}
\end{center}

The theorem starts at $k=2$.  At $k=1$ every vertex is a loop, the unique
ordinary minimum is $\A$, and the parity conclusion would be false.

\section{Stable PCRs and exact algebraic signs}
\label{app:technical}

\subsection{Stable rotation cycles}

\begin{lemma}[Fixed rotations in a stable PCR]
\label{lem:stable-pcr}
Let $C$ be an RC-stable PCR at even length $k$, over any fixed-point-free
complemented alphabet, and let $d$ be its minimal period.  Then $d$ is even
and $C$ contains exactly two reverse-complement-fixed words.
\end{lemma}

\begin{proof}
Choose $w\in C$ and $s\pmod d$ with $\RC(w)=R^sw$.  In cyclic position
notation,
\[
  w_r=\overline{w_{s-1-r}}.
\]
The positional involution $r\mapsto s-1-r$ cannot have a fixed point.  If
$d$ were odd, $2$ would be invertible modulo $d$ and
$2r\equiv s-1\pmod d$ would have a solution, a contradiction.  Thus $d$ is
even.  For even $d$, that congruence is solvable exactly when $s$ is odd, so
$s$ is even.

A rotation $R^iw$ is reverse-complement fixed precisely when
\[
  \RC(R^iw)=R^{-i}\RC(w)=R^{s-i}w=R^iw,
\]
or $2i\equiv s\pmod d$.  Since $d$ and $s$ are even, this congruence has
exactly $\gcd(2,d)=2$ solutions modulo $d$.
\end{proof}

\begin{lemma}
On words of odd length, reverse complement has no fixed point.
\end{lemma}

\begin{proof}
The central letter of a fixed odd-length word would equal its complement.
\end{proof}

These facts permit equivariant representatives on stable zero PCRs, but do
not by themselves imply global acyclicity; Theorem~\ref{thm:arbitrary-zero}
is still essential.

\subsection{Polynomial-bit exact sign determination}

We justify Corollary~\ref{cor:complexity}.  In this subsection only,
specialize the real weight map used by the existence proof to an
integer-valued map.  Put
\[
  c=2\cos(2\pi/k),\qquad d=\varphi(k)/2,
  \qquad B=\max_{a\in\A}|s(a)|.
\]
For $k\geq4$, $c$ is an algebraic integer of degree $d$.  If $\Psi_k$ is its
monic minimal polynomial, it is recovered from the reciprocal cyclotomic
identity
\begin{equation}
  \Phi_k(z)=z^d\Psi_k(z+z^{-1}).
  \label{eq:reciprocal-cyclotomic}
\end{equation}
Classical minimal-polynomial formulas provide the same representation
\cite{WatkinsZeitlin1993}.
Among the real conjugates of $c$, the chosen value is the largest one; this
property gives a canonical exact isolating interval for the root of
$\Psi_k$ at which all subsequent signs are evaluated.

Define integer polynomials
\[
  C_0=2,\ C_1=x,\ C_{j+1}=xC_j-C_{j-1},
  \qquad
  S_0=0,\ S_1=1,\ S_{j+1}=xS_j-S_{j-1}.
\]
At $x=c$,
\[
  C_j(c)=2\cos(2\pi j/k),
  \qquad
  S_j(c)=\frac{\sin(2\pi j/k)}{\sin(2\pi/k)}.
\]
Since $\sin(2\pi/k)>0$, every sign or zero used in the seed and midpoint
rules reduces to an integer polynomial at $c$:
\begin{align*}
  2\operatorname{Re}P_s(w)
    &=\sum_j s(w_j)C_{j+1}(c),\\
  \operatorname{sign}\operatorname{Im}P_s(w)
    &=\operatorname{sign}\sum_j s(w_j)S_{j+1}(c),\\
  \operatorname{sign}\lambda_s(u)
    &=\operatorname{sign}\sum_j s(u_j)S_{j+1}(c),\\
  2r_s(u)
    &=\sum_j s(u_j)\bigl(C_{j+1}(c)-2\bigr).
\end{align*}
Reducing a polynomial modulo $\Psi_k$ decides exact zero: the value vanishes
at $c$ precisely when the remainder is the zero polynomial.

For a nonzero remainder $g$, each conjugate $c_i$ of $c$ lies in $[-2,2]$.
The elementary bounds
$|C_j(c_i)|\leq2$ and $|S_j(c_i)|\leq j$ imply the common safe estimate
\[
  |g(c_i)|\leq M:=2Bk(k+1).
\]
Because $g(c)$ is a nonzero algebraic integer, its field norm is a nonzero
rational integer.  Therefore
\begin{equation}
  |g(c)|\geq M^{-(d-1)}.
  \label{eq:norm-gap}
\end{equation}
Certified interval evaluation below half this gap determines the sign.

The coefficients of $\Phi_k$, $\Psi_k$, the recurrences, and their remainders
have bit length polynomial in $k$ and $\log(B+1)$.  Standard
Sturm--Habicht real-root isolation and sign evaluation operate in polynomial
bit complexity \cite{EmirisTsigaridas2006}.  Equation~\eqref{eq:norm-gap}
requires only $O(k(\log B+\log k))$ refinement bits.  Scanning at most $k$
rotations handles a deterministic zero-PCR tie.  This proves the claimed
polynomial preprocessing, query, and workspace bounds without a real-RAM or
floating-point assumption.

\section{Finite validation boundaries}
\label{app:finite}

The executable binary panel has four epistemic roles: it verifies the
left-rotation and gradient conventions; exercises negative-ray,
strict-crossing, and zero-sector cases; replays every legal firing and
terminal invariant; and rejects convention mutations.  It neither
interpolates in $k$ nor tests the alphabet-general theorem.

\begin{table}[ht]
\centering
\small
\begin{tabular}{rrrrrrr}
\toprule
$k$ & PCRs & zero PCRs & stable zero & paired zero & $|\supp\chi|$ & firings\\
\midrule
2  & 3   & 0  & 0 & 0 & 0   & 0\\
4  & 6   & 3  & 1 & 1 & 2   & 1\\
6  & 14  & 5  & 1 & 2 & 10  & 5\\
8  & 36  & 6  & 2 & 2 & 52  & 26\\
10 & 108 & 9  & 1 & 4 & 220 & 110\\
12 & 352 & 19 & 5 & 7 & 940 & 470\\
\bottomrule
\end{tabular}
\caption{Exact binary convention-assurance panel.  PCRs use distinct
rotations, and ``paired zero'' counts PCR pairs.}
\label{tab:validation}
\end{table}

The total is 612 legal firings.  Runtime and envelope metadata are excluded
from the stable scientific payload.  The paper proof, not this table or its
hash, is authority for every all-order statement.

\begingroup
\footnotesize
\bibliographystyle{plain}
\bibliography{refs}

@article{Mykkeltveit1972,
  author  = {Mykkeltveit, Johannes},
  title   = {A Proof of Golomb's Conjecture for the de Bruijn Graph},
  journal = {Journal of Combinatorial Theory, Series B},
  volume  = {13},
  number  = {1},
  pages   = {40--45},
  year    = {1972},
  doi     = {10.1016/0095-8956(72)90006-8},
  note    = {\url{https://doi.org/10.1016/0095-8956(72)90006-8}}
}

@article{ChamparnaudHanselPerrin2004,
  author  = {Champarnaud, Jean-Marc and Hansel, Georges and Perrin, Dominique},
  title   = {Unavoidable Sets of Constant Length},
  journal = {International Journal of Algebra and Computation},
  volume  = {14},
  number  = {2},
  pages   = {241--251},
  year    = {2004},
  doi     = {10.1142/S0218196704001700},
  note    = {\url{https://doi.org/10.1142/S0218196704001700}}
}

@article{MarcaisDeBlasioKingsford2024,
  author  = {Mar\c{c}ais, Guillaume and DeBlasio, Dan and Kingsford, Carl},
  title   = {Sketching Methods with Small Window Guarantee Using Minimum Decycling Sets},
  journal = {Journal of Computational Biology},
  volume  = {31},
  number  = {7},
  pages   = {597--615},
  year    = {2024},
  doi     = {10.1089/cmb.2024.0544},
  note    = {\url{https://doi.org/10.1089/cmb.2024.0544}}
}

@article{MarcaisElderKingsford2024,
  author  = {Mar\c{c}ais, Guillaume and Elder, C. S. and Kingsford, Carl},
  title   = {k-nonical Space: Sketching with Reverse Complements},
  journal = {Bioinformatics},
  volume  = {40},
  number  = {11},
  pages   = {btae629},
  year    = {2024},
  doi     = {10.1093/bioinformatics/btae629},
  note    = {\url{https://doi.org/10.1093/bioinformatics/btae629}}
}

@article{PellowEtAl2023,
  author  = {Pellow, David and Pu, Lianrong and Ekim, Bari\c{s} and Kotlar, Lior and Berger, Bonnie and Shamir, Ron and Orenstein, Yaron},
  title   = {Efficient Minimizer Orders for Large Values of k Using Minimum Decycling Sets},
  journal = {Genome Research},
  volume  = {33},
  number  = {7},
  pages   = {1154--1161},
  year    = {2023},
  doi     = {10.1101/gr.277644.123},
  note    = {\url{https://doi.org/10.1101/gr.277644.123}}
}

@article{WatkinsZeitlin1993,
  author  = {Watkins, William and Zeitlin, Joel},
  title   = {The Minimal Polynomial of $\cos(2\pi/n)$},
  journal = {The American Mathematical Monthly},
  volume  = {100},
  number  = {5},
  pages   = {471--474},
  year    = {1993},
  doi     = {10.1080/00029890.1993.11990434},
  note    = {\url{https://doi.org/10.1080/00029890.1993.11990434}}
}

@misc{EmirisTsigaridas2006,
  author  = {Emiris, Ioannis Z. and Tsigaridas, Elias P.},
  title   = {Computations with One and Two Real Algebraic Numbers},
  year    = {2005},
  eprint  = {cs/0512072},
  archivePrefix = {arXiv},
  note    = {\url{https://arxiv.org/abs/cs/0512072}}
}
\endgroup

\end{document}